\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}

\newcommand{\CC}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\dd}{\mathrm d}

\newcommand{\CH}{\operatorname{CH}}

\newcommand{\pr}{\operatorname{pr}}
\title[A correspondence for reciprocal periods]{A ruled correspondence for reciprocal periods and a reduction by two dimensions}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\subjclass[2020]{Primary 14C25, 14D07. Secondary 14J28, 14J32, 33C45}
\keywords{Algebraic correspondence, Kodaira--Spencer class, Legendre polynomial, K3 surface, Kummer fibration, trivalent tree, multiplication kernel}
\begin{document}
\begin{abstract}
We give an algebraic correspondence from the reciprocal family of
cyclic double covers to a chain of quadratic kernels of dimension
two less. We specialize the graph of a rational change of variables
before restricting it to a ruled divisor. Cup product with the
Kodaira--Spencer class computes the effect on the normal derivative
by the degree of a map of projective lines. The extended top form
shows that the projective chain has canonical singularities in
arbitrary dimension. For four, five and six rows the resulting targets
are an elliptic curve, a K3 surface and a threefold fibred by Kummer
surfaces. In each case we identify the complete relevant eigenspace.
The dimension-independent construction also produces a subvariation
on higher dimensional resolutions. For every trivalent tree we
transport the distinguished period by algebraic correspondences
and obtain birational flips after retaining one square root at
each vertex. Over odd finite fields we compute the exact defect
of a flip and give an associative extension by three states. The corrected
tree identity holds in a relative Grothendieck ring over any
field of characteristic different from two. In characteristic
zero all even-sign quotients have isomorphic birational Chow
motives away from two. Oriented polygon data give planar changes
satisfying the pentagon. For five leaves this gives ordinary
Chow isomorphisms on the transcendental surface motives and on
the negative relative summands over a common smooth base.
\end{abstract}
\maketitle
\tableofcontents
\section{Statement and conventions}
Write $\tau z=z+z^{-1}$. Let $d\ge4$, $n=d-1$, $m=d-3$.
Take nonzero $h_1,\ldots,h_d$ over $\CC$, put $A_i=\tau h_i$,
and assume $h_i^2\ne1$ and $\prod h_i^{\sigma_i}\ne1$ for every
$\sigma_i=\pm1$. Use the one-parameter deformation
\begin{equation}\label{cover}
 \prod z_i=t,\qquad w^2=\prod_{i=1}^d(\tau z_i-A_i),\qquad
 \eta_t=\frac{\bigwedge_{i=1}^{d-1}\dd\log z_i}{w}.
\end{equation}
At $t=1$ let $W$ be the smooth model of \cite{Cyc}, reviewed below.
The parameters are ordered, and all statements about variations
refer to a nonempty Zariski open with these independent parameters.
Write $V_{\rm sm}$ for the anti-deck part of $H^n(W,\Q)$ with
eigenvalue $(-1)^{n+1}$ for $z_i\mapsto1/z_i$, $w\mapsto w$.
The latter operation can be taken on the singular quotient before
separating the branch components.

Set
\[
 Q(a,b,c)=a^2+b^2+c^2-abc-4,\qquad
 Q_{ij}(v)=Q(A_i,A_j,v)=(v-\tau(h_ih_j))(v-\tau(h_i/h_j)).
\]
On the $m$-fold product of projective lines consider a double cover
in the square root bundle $\mathcal O(2,\ldots,2)$, given by
\begin{equation}\label{chain}
 k^2= Q_{12}(v_1)
 \left(\prod_{j=1}^{m-1} Q(v_j,A_{j+2},v_{j+1})\right)
 Q_{d-1,d}(v_m).
\end{equation}
Write $Y$ for this projective double cover, $H(v)$ for the affine
branch polynomial and $Z$ for a smooth projective resolution with
the deck action. A projective resolution compatible with this
action exists by functorial resolution in characteristic zero
\cite{BMT}.
When $m=1$, the two quadratics use the same variable.

\begin{introtheorem}\label{main}
On an open set of parameters there is a rational algebraic
correspondence of codimension $n-1$ on $W\times Z$ inducing an injection
\[
 V_{\rm sm}(1)\longrightarrow H^m(Z,\Q)^- .
\]
The minus denotes the involution of \eqref{chain}.
Before twisting, the image of the normal Higgs derivative of
$\eta_t$ at $t=1$ is, up to sign and with algebraic trace convention,
\[
             2\frac{\dd v_1\wedge\cdots\wedge\dd v_m}{k}.
\]
The construction works in any characteristic-zero field of definition
of the ordered normalized data and models, after shrinking the
parameter space. Over $\CC$ the image is the smallest rational
subvariation containing the top form on the right.
\end{introtheorem}
\begin{introtheorem}\label{low}
For $4\le d\le6$ a crepant model can be chosen for $Z$.
The injection of Theorem~\ref{main} is onto its indicated target.
The Hodge polynomials of these targets are respectively
\[
  1+t,\qquad 1+5t+t^2,\qquad 1+6t+6t^2+t^3.
\]
For five rows the very general K3 surface has Picard number fifteen.
For six rows the threefold has $(h^{1,1},h^{2,1})=(24,6)$.
\end{introtheorem}

\begin{introcorollary}\label{can}
For every $d\ge4$ under the initial exclusions, $Y$ is normal with
trivial dualizing line and canonical singularities. Every smooth
projective resolution has all positive plurigenera equal to one
and $h^{i,0}=0$ for $0<i<m$. In particular its Kodaira dimension is
zero. Existence of a crepant resolution is asserted here only on
the open of Theorem~\ref{low} for $4\le d\le6$.
\end{introcorollary}
\begin{introtheorem}\label{trees}
Replace the path of kernels in \eqref{chain} by any labelled
trivalent tree as in Section~\ref{treechange}. Theorem~\ref{main}
and the canonical-singularity and Hodge-vanishing conclusions of
Corollary~\ref{can} still hold. After fixing the orders of the
edge differentials, normalized flip correspondences identify
the distinguished subvariations independently of the flip path.
On the covers with one square root per vertex the flips are
birational and preserve the volume form up to orientation.
Canonicity extends to all intermediate even-sign quotients
(Corollary~\ref{inter}).
\end{introtheorem}
\begin{introtheorem}\label{finiteintro}
Over every odd finite field $\F_q$ the sum of
$\chi(\prod_\nu Q_\nu)$ over the affine internal edges of a
trivalent tree is independent of the tree modulo $q$. An explicit
semisimple Frobenius algebra of dimension $q+3$ gives a correction
which is exactly independent of the tree, and extends to all
connected trivalent graphs with fixed first Betti number and leaves.
The corrected tree identity lifts to relative virtual classes
over fields of characteristic different from two
(Theorem~\ref{relative}).
\end{introtheorem}
The proof of Theorem~\ref{finiteintro} is given in
Section~\ref{exacttree}. Its geometric input is local in four
flags and does not require the period theorems.
We use the irreducibility and ranks in \cite{Rec}, whose precise
role is given below. The cycle and the nonvanishing calculation
do not require those results. The four-row construction supplies
a cycle for the elliptic realization in \cite{Rec}. We do not assert
an equality of the full Chow projectors in arbitrary dimension.
Section~\ref{birchow} proves an isomorphism modulo Lefschetz twists,
a stabilized isomorphism in effective Chow motives and coherence
for a specified planar choice of flips.

\section{Inputs and proof strategy}
\begin{center}
\begin{tikzpicture}
\node[base] (a) at (0,0) {Pairwise rational\\change of variables};
\node[ext] (b) at (5,0) {Smooth cyclic model\\and periods \cite{Cyc,Rec}};
\node[base] (c) at (10,0) {Resolution of the\\chain in low dimension};
\node[main] (d) at (0,-2) {Specialized graph\\and diagonal ruling};
\node[main] (e) at (5,-2) {Normal derivative\\and degree-two trace};
\node[base] (f) at (10,-2) {Sign Euler number\\and divisor classes};
\node[main] (i) at (0,-4) {Canonical singularities\\of the chain};
\node[main] (g) at (5,-4) {Injection in\\all dimensions};
\node[main] (h) at (10,-4) {Isomorphisms for\\four to six rows};
\node[base] (j) at (0,-6) {Common cubic and\\separate roots};
\node[main] (k) at (5,-6) {Distinguished periods\\on all trees};
\node[main] (l) at (10,-6) {Affine defect and\\three extra states};
\foreach \u/\v in {a/d,b/e,d/e,c/f,e/g,e/i,f/h,g/h,j/k,g/k,i/k}\draw[arr](\u)--(\v);
\draw[arr] (j.south) -- ++(0,-.35) -| (l.south);
\end{tikzpicture}
\end{center}
The dashed box designates the period input. For clarity, the precise
facts used are as follows. Compactify the product constraint in
$(\PP^1)^d$, subdivide the cones on products of simplices by the
staircase triangulations and take the double cover. The branch
divisors meet normally, since the free coordinates on any boundary
stratum are independent and the full transversal selection is
excluded. Separate them by blowing up pairs as in \cite{Cyc}.
The resulting $W_t$ form a smooth projective family near $1$ with
holomorphic form \eqref{cover}. Indeed the product of the quadratic
polynomials $1-A_i z_i+z_i^2$ is $tw^2$, so this is the gauged
normalization of \cite{Rec}, locally in $t$. Pullback preserves
the anti-deck part because the reduced fibres over each blowup
centre are projective lines with trivial action on cohomology.

We use the reciprocal splitting and the proposition on the two
differential systems of \cite{Rec}. On the normalized family
$V_{\rm sm}$ is irreducible, also on connected finite \'etale
covers. For the passage to normalized data, adjoin the square
roots $\gamma_i$ of the row products with $\prod_i\gamma_i=1$.
The resulting parameter space is the product of the normalized
open in the $h_i$ and the torus of row scalings $\gamma_i$ of
product one. Rescaling the coordinates trivializes the family
along that torus as in Section~\ref{normal}. Thus the monodromy
is unchanged upon taking the normalized slice, also after
pulling back a connected finite \'etale cover of that slice.
The Hodge polynomial is
\begin{equation}\label{poly}
  \frac12\sum_{j=1}^{\lfloor n/2\rfloor}
            \binom{2j}{j}t^j(1+t)^{n-2j}.
\end{equation}
The Higgs derivative in direction $t\partial_t$ is in this
summand, since inversion covers $t\mapsto1/t$ with sign $(-1)^n$
on the volume line. These claims use only the quadratic case
of \cite{Cyc}. The injection follows from nonvanishing and
irreducibility. The surjections need separate geometry on the
target. Double-cover resolutions and Kummer fibrations have a
substantial earlier literature, including \cite{IL,KS}. We treat
the particular kernels and the map from the reciprocal character.

\section{A pair transformation and its iteration}
For a pair with arguments $\tau a$ and $B$ put $x=zz'$,
$T=\tau x$, and
\[
 D=\frac{a^{-2}-Bx/a+x^2}{x},\qquad
 r=T-D\frac{z-a}{z-a^{-1}},\qquad
 J=\frac{D(a-a^{-1})z}{(z-a^{-1})^2}.
\]
Over the rational function field in $x,B$ this is a fractional
linear change of $z$ as $a^2\ne1$. The elementary identity is
\begin{equation}\label{pair}
 (T-r)Q(\tau a,B,r)
      =J^2(\tau z-\tau a)(\tau(x/z)-B),
 \qquad \dd r=-J\,\dd\log z\pmod{\dd x,\dd B}.
\end{equation}
For the first equality insert $T-r=D(z-a)/(z-a^{-1})$ and use
\[
 Q(\tau a,B,r)=
 \frac{D(a-a^{-1})^2(z^2-Bxz+x^2)}
      {x(z-a^{-1})^2}.
\]
The second follows by differentiation. In particular the new second
argument $B$ need not be parametrized by an additional square root.

Apply \eqref{pair} first to rows $1,2$, then successively combine
the product of the preceding rows with row $j$ for $3\le j\le d-2$.
Use the new row as the first input, so that $B$ is the variable
retained at the preceding step. Write $v_j$ for the successive
retained variables in order of production and set $r=v_m$.
Combine the final two rows separately, retaining a variable $s$.
With $x=\prod_{i\le d-2}z_i$, the two remaining products are $x$ and
$t/x$. Put
\[
 F(v,s)=Q_{12}(v_1)
 \left(\prod_{j=1}^{m-1} Q(v_j,A_{j+2},v_{j+1})\right)Q_{d-1,d}(s).
\]
The model is now
\begin{equation}\label{mt}
 U^2=(\tau x-r)(\tau(t/x)-s)F(v,s),\qquad
 \eta_t=\pm\frac{\dd v_1\wedge\cdots\wedge\dd v_m\wedge
                   \dd s\wedge\dd\log x}{U}.
\end{equation}
At each step replace the old square root by its product with $J$.
All logarithmic product changes have determinant $\pm1$.
The terms in $\dd B,\dd x$ in \eqref{pair} disappear in the exterior
product because the other retained variables and the product
coordinate occur there. This proves both assertions of \eqref{mt}
by induction.

\paragraph{A smooth neighbourhood of the ruling.}
Retain $x\in\PP^1$ and restrict the affine $(v,s)$ to $F(v,s)\ne0$.
At zero the equation for $xU$ has factors
$x^2-rx+1$ and $x^2/t-sx+t$, and analogously at infinity.
The displayed differential is regular and nonvanishing on the
unbranched charts at those points. Elsewhere the two branch
coordinates are $p=\tau x-r$ and $q=\tau(t/x)-s$, independent
by their derivatives in $r,s$. Blow up $p=q=0$ on the base and
divide the square root by the exceptional equation.
For instance on $q=p b$ the cover has equation
$(U/p)^2=bF$. This gives a smooth quasi-projective family $M_t$
over a neighbourhood of $1$ with regular volume form, as is
also seen by substituting in \eqref{mt}.

At $t=1$ the diagonal $s=r$ has a strict transform on the cover
parametrized by
\begin{equation}\label{j}
 j:\PP^1\times Z^\circ\longrightarrow M_1,\qquad
 s=r,\qquad U=(\tau x-r)k,
\end{equation}
where $Z^\circ$ is the affine unbranched part of \eqref{chain}
with $r\ne\pm2$. When $p=0$ use $b=1$, $U/p=k$.
The formulas for $xU$ and $U/x$ at the ends give a regular
morphism over the entire projective line. The right side of
\eqref{chain} is generically nonsquare, having simple order at
an endpoint component. Thus this ruling is defined over a dense
open of an integral target. We may shrink $Z^\circ$ to the locus
where the chosen resolution is an isomorphism. The whole
$\PP^1$ above that open is retained.

\section{Specializing the graph before restriction}
The map of \eqref{mt} to the original smooth projective model is
birational. Restricting its rational formula directly to the whole
ruling could miss components. We record a specialization argument
that works even if the birational map has indeterminacies over the
central parameter.

\begin{lemma}\label{graph}
Let $\mathcal M,\mathcal W$ be smooth families of relative dimension
$n$ over a smooth integral curve with distinguished point $o$.
Assume the total spaces and central fibres are integral, that
$\mathcal M$ is quasi-projective and that $\mathcal W$ is projective over
the curve. A birational map $\mathcal M\dashrightarrow\mathcal W$
over the curve is assumed birational also on a dense open of the
central fibre. There are a smooth projective compactification $M'$
of $M=\mathcal M_o$ and a cycle $G\in\CH^n(M'\times W)_\Q$,
$W=\mathcal W_o$, with the following property. For a holomorphic
algebraic $n$-form $\omega$ on $W$, the restriction of
$G^*\omega$ to $M$ is the rational pullback. Moreover, in
$H^1(M,\Omega_M^{n-1})$,
\[
 (G^*(\kappa_W\lrcorner\omega))|_M
     =\kappa_M\lrcorner((G^*\omega)|_M),
\]
where $\kappa$ denotes the Kodaira--Spencer class at $o$
for the same tangent vector and $G^*$ acts from $W$ to $M'$.
\end{lemma}
\begin{proof}
Compactify $\mathcal M$ projectively over the curve and resolve the
total space and the central divisor away from the given smooth open
by embedded resolution \cite{Hir}. The component containing $M$ is
smooth projective and gives $M'$. The resulting total space times
$\mathcal W$ over the curve is smooth since $\mathcal W$ is smooth
over the base. Take the graph closure in it and intersect with
the Cartier divisor $M'\times W$. This defines $G$, including
all contributions at indeterminacies. Over the central open of
definition the graph occurs with multiplicity one. A regular
top form agrees with its pullback there and hence on $M$ wherever
both are defined.

Here are details for the contraction identity. Put
$\beta=\operatorname{cl}(G)|_{M\times W}$ in coherent cohomology
$H^n(\Omega^n)$. The class lifts to $H^n$ of the absolute $n$-forms
of the total fibre product restricted to $P=M\times W$.
Write $\mathcal P$ for the smooth total product near $P$. For a
local parameter $u$ at $o$ the exact sequence in question is
\[
 0\longrightarrow \Omega_P^{n-1}\otimes\langle\dd u\rangle
 \longrightarrow \Omega_{\mathcal P}^n|_P
 \longrightarrow \Omega_P^n\longrightarrow0.
\]
To see the lift, compactify the smooth total product in a smooth projective
variety, keeping the above product as an open. The central
$M'\times W$ stays closed by properness. Take the Hodge
class of the graph closure there. Its pullback to the smooth
projective divisor $M'\times W$ is the class of the intersection
by compatibility of cycle classes with Gysin pullback \cite{Ful},
and restriction of the absolute forms gives the desired lift.
The connecting map for absolute differentials restricted to a smooth
fibre is contraction with the Kodaira--Spencer class. It therefore
annihilates $\beta$. By the product rule, contraction of
$\beta\smile\pr_W^*\omega$ is $\beta\smile\pr_W^*(\kappa_W\lrcorner
\omega)$ since $\beta$ has even total degree. Trace over $W$
commutes with contraction here. Indeed in the coherent K\"unneth
decomposition only the terms in $\Omega_W^n$ with cohomology degree
$n$ can contribute. The $W$ contraction lowers the form degree
below $n$ and the $M$ contraction commutes with this trace.
This proves the formula without requiring local topological
triviality at infinity for $\mathcal M$.
\end{proof}

Apply the lemma at $t=1$ to \eqref{mt}. To check the central
birationality, first choose the product $x$ as a free coordinate.
In the first block the successive partial products up to $x$
are independent coordinates before the pair substitutions.
Each substitution trades one of them for a retained variable by
an invertible fractional linear map over the field of the others.
Its factor $D$ is nonzero generically, since the next partial
product is free and independent of the previous retained variables.
For the last two rows the product is $1/x$ on the central fibre,
still nonconstant, and $B$ is constant. Thus $D$ does not vanish
identically there either. Multiplication of the square root by
the Jacobians also remains invertible on a dense open.

Denote by $J_0$ the closure
of the graph of \eqref{j} on $(\PP^1\times Z)\times M'$.
The desired correspondence acts by
\begin{equation}\label{action}
       \pr_{Z*}\circ J_0^*\circ G^* .
\end{equation}
All spaces in this composition are smooth projective. The last
trace in the order of application integrates over a projective
line, reducing the cohomological degree by two. The resulting
cycle thus has codimension $n-1$ on $W\times Z$. Over $Z^\circ$
the graph $J_0$ acts by ordinary pullback. This allows the entire
calculation of the target holomorphic form to be made there.

\section{The normal derivative on the ruling}\label{normal}
Compute the contraction in Lemma~\ref{graph} using lifts of
$t\partial_t$ at $t=1$. On the complement of $q=0$, away from
the exceptional locus, keep $x,v,s$ fixed, differentiating the
square root by its equation. The lift is regular there, including
over $p=0$ and at zero and infinity in the indicated charts.
Near $p=q=0$ keep $x,v,q$ fixed. The second lift has
\[
          \dot s=\left.t\partial_t\tau(t/x)\right|_{t=1}
                 = x^{-1}-x .
\]
It preserves $p,q$ and lifts across the blowup and normalization
since $F$ is a unit. These two kinds of open set cover the ruling.
On their overlaps contract \eqref{mt} by the difference of the
two lifts and restrict along $j$. Up to a uniform sign this gives
\[
   \frac{\dd v_1\wedge\cdots\wedge\dd v_m}{k}
       \wedge \frac{\dd_x(\tau x)}{\tau x-r}.
\]
Put $f=\tau x-r$. On the ruling the first lift is available on
$\PP^1\setminus\{f=0\}$ and the second on
$\PP^1\setminus\{0,\infty\}$. On the latter open $p,q$ are regular,
and the lift preserving them is regular wherever $F$ is a unit.
Over the function field of $Z$ these are exactly the inverse
images of the two standard opens under
\[
 [X:Y_0]\longmapsto[X^2-rXY_0+Y_0^2:XY_0].
\]
The two quadratics have no common zero. Consequently
$\dd_x f/f$ represents, up to sign, the pullback of the
\v Cech class $\dd z/z$ of $\mathcal O_{\PP^1}(1)$ by a morphism
of degree two. Its algebraic Serre trace is $\pm2$. Equivalently
the residues at the two roots of $x^2-rx+1$ are both one.
The poles at zero and infinity are outside the overlap and do
not enter that sum. The degree computation needs no splitting
of the roots. This proves that \eqref{action} on the normal
Higgs derivative gives the claimed nonzero form. In particular
\[
 \alpha=\frac{\dd v_1\wedge\cdots\wedge\dd v_m}{k}
\]
extends regularly to $Z$ because the correspondence acts between
smooth projective varieties and lands in $H^0(Z,\Omega_Z^m)$
on this Hodge component. This conclusion applies fibre by fibre
under the initial exclusions. It uses neither irreducibility
nor a rank calculation.

\begin{proof}[Proof of Corollary~\ref{can}]
We first check the entire projective branch divisor.
The two roots of each endpoint factor differ by
$(h_i-h_i^{-1})(h_j-h_j^{-1})\ne0$. For $m=1$ the two pairs
are disjoint by the transversal exclusion. Each inner factor
$Q(x,A,y)$ is irreducible since it is monic in $x$ with
discriminant $(A^2-4)(y^2-4)$, a nonsquare in $\CC(y)$.
The inner factors use distinct adjacent pairs of variables.
Homogenize the factors separately in their actual multidegrees.
Each is monic of degree two in every variable it uses.
At a generic point of a coordinate divisor at infinity all
the corresponding leading coefficients are therefore nonzero,
and factors in the other variables are generically units.
There is no component supported at infinity. The branch is
reduced and the integral hypersurface cover is regular in
codimension one and Cohen--Macaulay, hence normal.

Write $B=(\PP^1)^m$. The square root bundle is $K_B^{-1}$,
so adjunction gives $\omega_Y\simeq\mathcal O_Y$ with generator
$\alpha$ up to a constant. At a smooth branch point a local branch
parameter is a square, so its differential divided by the square
root is twice the differential of that root. At infinity changing
$v_j$ to $u_j=1/v_j$ changes the square root to $u_j^2 k$ and
replaces $\dd v_j/k$ by $-\dd u_j/(u_j^2 k)$. These transformations
work simultaneously at any choice of infinite coordinates.
The formula on the regular locus determines the dualizing section
by reflexivity.

Take a log resolution for $Z$ in the preceding calculation.
Up to this point no deck projector on $Z$ is required. The divisor of the pullback of $\alpha$ is the
relative canonical divisor. Its effectivity proves canonicity.
In particular this argument permits positive discrepancies.
On any smooth projective resolution powers of this form give
nonzero pluricanonical sections. Conversely these sections
restrict over the isomorphic locus and extend across its complement
of codimension at least two on $Y$ by normality. Since $Y$ is
integral and projective with trivial dualizing line, each such
space has dimension one.

Canonical singularities are rational in characteristic zero
\cite[\S2.5, (2.88)]{Kol}. Thus structure sheaf cohomology is
unchanged on resolution. The finite cover has direct image
$\mathcal O_B\oplus K_B$ for its structure sheaf. K\"unneth and
Hodge symmetry give the asserted vanishings.
\end{proof}

\paragraph{An integral consequence.}
With $\dd^2 v$ denoting planar area, the same argument yields
\[
  \int_{\CC^m}\frac{\prod_j \dd^2 v_j}{|H(v)|}<\infty .
\]
Up to a positive constant, twice this integral is the squared
norm of $\alpha$ on $Z$, by integration over the two unbranched
sheets. The omitted proper algebraic sets have measure zero
on the smooth model. Compactness and regularity control both
the finite singularities and the ends.

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
All constructions can be carried out over the generic field of
the ordered parameters and spread over an open, using characteristic
zero resolution. Project to the negative deck part on $Z$.
The image just computed is unchanged. Over this open the cycles
act on rational variations of Hodge structure, hence their kernel
on $V_{\rm sm}$ is a subvariation. Irreducibility on the original
open persists on a smaller Zariski open by surjectivity on fundamental
groups. Thus the action is injective there. By Corollary~\ref{can}
the computed image spans the unique top line. Every subvariation
containing it intersects the irreducible image nontrivially and
contains that image. The field assertion for normalized data
follows by forming the graph, the ruling and the intersections
over the field of definition, with the compactifications chosen
there by characteristic-zero resolution.
\end{proof}

\paragraph{Descent for ordered pairs.}
A normalization issue matters for the algebraic correspondence.
Suppose the original slopes are $(a_i,b_i)$ over a characteristic-zero
field with $\prod_i a_i b_i=1$. Choose $\gamma_i^2=a_i b_i$ with
$\prod_i\gamma_i=1$ and put $h_i=a_i/\gamma_i$. On $\prod z_i'=t$
substitute $z_i=\gamma_i z_i'$. Equation \eqref{cover} becomes
\[
             w^2=t^{-1}\prod_i(1-a_i z_i')(1-b_i z_i').
\]
In particular the deformation and the form $\eta_t$ on this model
are defined over the original field. On the target put
$g_j=\prod_{i=1}^{j+1}\gamma_i$ and use coordinates
\[
          v'_j=g_j v_j,\qquad k'=(\prod_{j=1}^m g_j)k .
\]
The resulting equation has coefficients in the original field.
Indeed changing $\gamma_i$ by signs $\delta_i$ of product one
multiplies $A_i$ by $\delta_i$, and $v_j$ by
$\prod_{i\le j+1}\delta_i$ at fixed $v'_j$. Every triple in a
$Q$ factor acquires signs of product one. The scaling factor of
$k^2$ is rational over this field. Moreover
$\bigwedge_j\dd v'_j/k'=\bigwedge_j\dd v_j/k$ on fibres.

In fact the rational transformation itself descends before taking
the graph. In the notation of \eqref{pair}, for signs
$\epsilon,\epsilon'$ direct substitution gives
\[
 (a,B,z,x)\longmapsto
 (\epsilon a,\epsilon'B,\epsilon z,\epsilon\epsilon' x)
 \quad\Longrightarrow\quad
 (r,J)\longmapsto(\epsilon\epsilon' r,\epsilon\epsilon' J).
\]
Set $\Delta_j=\prod_{i\le j+1}\delta_i$. The successive variables
$v_j$ and their Jacobians acquire the signs $\Delta_j$ by induction.
The final pair variable $s$ and its Jacobian acquire
$\delta_{d-1}\delta_d=\Delta_m$, which is also the sign on $x$.
Thus $U$ acquires $\Delta_m\prod_j\Delta_j$. Introduce
\[
 x'=x/g_m,\qquad s'=g_m s,\qquad
 U'=g_m\Big(\prod_{j=1}^m g_j\Big)U,\qquad r'=v'_m .
\]
Together with the $v'_j$ these are invariant rational functions
of the original ordered data and source coordinates. In the new
coordinates \eqref{mt} reads
\[
 U'^2=p'q'F',\quad
 p'=g_m^2 x'+1/x'-r',\qquad
 q'=t/x'+g_m^2x'/t-s',\qquad
 F'=\Big(\prod_j g_j\Big)^2F
\]
where the arguments of $F$ are expressed in primed variables.
The three factors are defined over the original field.
The rational inverse descends as the inverse of the invariant
birational transformation. The volume form still has the
expression in \eqref{mt} with primed coordinates on the fibres.

The blowup centre is $p'=q'=0$ away from $x'=0,\infty$.
In the endpoint charts the equations for $x'U'$ and $U'/x'$
have respective nonzero leading products $tF'$ and $g_m^4 F'/t$.
Thus the entire open used for specialization is defined over
the original field. So is the ruling $s'=r'$, $U'=p'k'$ at $t=1$.
Since $(t\partial_t q')_{t=1}=-x'\partial_{x'}p'$, the normal
trace is the same degree-two calculation. Taking compactifications
and resolutions over the original field now gives \eqref{action}
directly for the ordered pairs.

\section{Four and five rows}
In the following computations take the parameters sufficiently
general. All exclusions consist of finitely many proper algebraic
conditions. For example, algebraically independent $h_i$ satisfy
them. A useful way to check transversality is to parametrize
\[
 Q(x,\tau a,y)=0\qquad\text{by}\qquad
           y=\tau u,\quad x=\tau(au).
\]
For finite $x,y$ this curve is smooth when $a^2\ne1$.
The two-valued projection to $y$ ramifies exactly at $y=\pm2$.
The closure has an ordinary node at $(\infty,\infty)$.
Indeed putting $X=1/x,Y=1/y$ gives after clearing denominators
\[
 X^2+Y^2-(\tau a)XY+((\tau a)^2-4)X^2Y^2=0.
\]
The two distinct tangents have ratios $a,a^{-1}$.
The same observations apply with $x,y$ interchanged.

For four rows the four branch values of \eqref{chain} are distinct
by the transversal exclusion. This is the elliptic curve of
\cite{Rec}. Its entire $H^1$ is negative for the deck transformation
and has dimension two. Thus \eqref{action} supplies the missing
algebraic correspondence on the normalized family. For the
original ordered pairs the descended curve is exactly the cubic
of \cite{Rec} up to isomorphism. In fact if $e_i$ denote its four
normalized quartic roots in the order
$\tau(h_1h_2),\tau(h_1/h_2),\tau(h_3h_4),\tau(h_3/h_4)$, then
$e'_i=g_1 e_i$ are defined over the original field. The primed
quartic has leading coefficient $g_1^{-2}$. With $L=(e'_2-e'_4)/(e'_2-e'_1)$ take
\[
 x=L(v'_1-e'_1)/(v'_1-e'_4),\qquad
 y=L(e'_1-e'_4)k'/(v'_1-e'_4)^2.
\]
The cubic coefficient is
$g_1^{-2}(e'_2-e'_1)(e'_3-e'_4)=-\prod_i(a_i-b_i)$.
Direct substitution gives $y^2=-\prod_i(a_i-b_i)x(x-1)(x-\lambda)$
with $\lambda=(e'_1-e'_3)(e'_2-e'_4)/((e'_1-e'_2)(e'_3-e'_4))$.
This retains the arithmetic twist in the correspondence.

For five rows use coordinates $x,y$. The branch consists of two
vertical and two horizontal fibres, and the nodal curve
$Q(x,A_3,y)=0$. Blow up its node. The exceptional curve does
not enter the branch. The remaining branch components are smooth
rational curves with twelve ordinary intersections. Four come
from the grid and four from each set of two fibres intersecting
the last component. Genericity excludes coincident intersections
and ramification over the grid values. Blow up the twelve points
and take the double cover along the disjoint strict transforms.

For a smooth centre of codimension $c$ with total branch multiplicity
$2(c-1)$ the transformed square-root line bundle is the pullback
minus $(c-1)$ exceptional divisors in additive notation.
The relative canonical divisor of the blowup is $(c-1)$ times
the exceptional divisor. Thus the branch remains anticanonical
twice, and the induced double-cover step is crepant. Locally divide
the old square root by the exceptional equation to power $c-1$.
Every centre used above satisfies this rule. The final rational
base $B$ has Picard number $2+1+12=15$. The smooth cover has
trivial canonical bundle and $h^{1,0}=0$ since the direct image
of its structure sheaf is $\mathcal O_B\oplus K_B$. It is a K3
surface. Its invariant cohomology is that of $B$ by finite
pushforward and averaging. Thus its negative $H^2$ has dimension
seven, and Theorem~\ref{main} gives equality by \eqref{poly}.
A nonzero rational flat class remaining of type $(1,1)$ on an
open would generate under continuation a subspace of that type,
contradicting irreducibility. The additional classes can occur
only in a countable union of proper loci. One can see algebraicity
here by adding multiples of a relative ample class to a divisor
and using the countably many projective relative Hilbert schemes.
A dominating component has locally constant divisor class after
taking a generically finite multisection. Hence the very general
Picard number is fifteen.

\section{Six rows and the Kummer fibration}\label{six}
In coordinates $x,y,z$ write the branch as the two endpoint pairs
$Q_{12}(x)=0$, $Q_{56}(z)=0$, and
\[
           L:\ Q(x,A_3,y)=0,\qquad R:\ Q(y,A_4,z)=0.
\]
We resolve this model explicitly. In particular two tangencies
in the finite chart enter the Euler calculation.

\subsection{Resolution at infinity}
Blow up the point where $x,y,z$ are all infinite, then the two
disjoint strict transforms of the lines $x=y=\infty$ and
$y=z=\infty$. These centres have multiplicities $4,2,2$.
They resolve the two nodal cylinders near infinity.
To check this near the point use the analytic coordinates
$u,v,w$ defined by $x=\tau u,y=\tau v,z=\tau w$ near zero.
The branches become the four planes
$u=h_3^{\pm1}v$, $w=h_4^{\pm1}v$.
On the first exceptional plane these are two pairs of lines.
Blowing up their respective vertices leaves transverse intersections
between the two pencils. In the chart $u/v,w/v$ they are two
vertical and two horizontal lines. At either vertex the other
pencil is absent and one ordinary blowup separates the two local
sheets. At points of one infinite line away from the triple
point the same two-sheet calculation applies, independently of
a possible transverse endpoint fibre. This proves normal crossings
near infinity.

\subsection{The two finite tangencies}
The intersection of $L$ and $R$ has two rational components
\[
       x=\tau(h_3 u),\quad y=\tau u,\quad
       z=\tau(h_4^{\pm1}u).
\]
At infinity their limits are the four distinct crossings on
the exceptional plane. In the finite chart the components meet
at $u=\pm1$ only. Indeed $x,y$ determine $u$ and $u^{-1}$
linearly since $h_3\ne h_3^{-1}$. The intersection is transverse
as an intersection of hypersurfaces away from these two points.
At either point the two local equations are analytically equivalent
to
\[
                      T=0,\qquad T-UV=0 .
\]
To see this, $y$ on $L$ is a function of $x$ with a nondegenerate
quadratic critical point, and $y$ on $R$ has the same property as
a function of $z$. Subtract the first graph from $y$ and factor
the difference of the two squares after one-variable coordinate
changes. Generic endpoint fibres avoid both points.
In the rest of the finite chart ordinary intersections with the
endpoint fibres are transverse. An endpoint rules out a critical
value by genericity and two endpoints cannot meet the two
cylinders at one point by the transversal exclusion.

Blow up one of these rational intersection components. Near the
tangencies this is the centre $T=U=0$. In the $U$-chart the strict
transforms have equations $T'=0$ and $T'=V$, now transverse.
In the $T$-chart one of them is absent. Away from the tangencies
this separates the chosen component at an ordinary crossing.
The remaining intersection curve is still rational and smooth,
as the same charts show. Now separate all remaining branch pairs
by the usual codimension-two blowups. In local normal crossing
coordinates a third component cuts a point from an intersection
curve, so this operation does not change the isomorphism type of
the other curves. The resulting double cover $Z$ is smooth projective
with trivial canonical bundle, $h^{1,0}=h^{2,0}=0$, by the same
direct image argument as above.

The pair centres after the three blowups at infinity, including
the first chosen component of $L\cap R$, have the following counts.
\begin{center}
\begin{tabular}{lr}
\toprule
Intersection & Rational curves\\\midrule
Endpoint grid &4\\
$x$ endpoints with $L$ and $z$ endpoints with $R$ &8\\
$x$ endpoints with $R$ and $z$ endpoints with $L$ &4\\
$L$ with $R$ &2\\\bottomrule
\end{tabular}
\end{center}
In the third row each original nodal curve has already been
normalized by the corresponding blowup at infinity. Thus the
final base has $h^{1,1}=3+3+18=24$ and zero third cohomology.
These give the invariant cohomology of the cover.

\subsection{No anti-invariant divisor class}
All of $H^2(Z,\Q)$ is algebraic by the $(1,1)$ theorem.
Use the fibration over $y$. Its geometric generic fibre is the
Kummer resolution for the product of the genus-one curves
\[
 E_y:\ U^2=Q_{12}(x)Q(x,A_3,y),\qquad
 F_y:\ V^2=Q_{56}(z)Q(y,A_4,z).
\]
Indeed generically one divides the product by the simultaneous
hyperelliptic involution, using $k=UV$, then resolves the sixteen
crossings of the grid of four by four branch fibres.
The curves are nonisogenous even over the algebraic closure of
$\CC(y)$. At a generic solution $y_0$ of $Q(e,A_3,y)=0$ for an
endpoint $e$ of $Q_{12}$, two of the four branch roots of $E_y$
coalesce simply and the others remain distinct. Thus its $j$ has a
pole by the Legendre cross-ratio formula. The second curve has good
reduction there. An isogeny would hold after finite extension, which
is impossible since potential good reduction is isogeny invariant
and the pole persists. Equivalently the classical modular polynomial
of a cyclic isogeny is monic in either $j$ and any isogeny between
elliptic curves reduces to a cyclic one after removing a full
multiplication kernel.

The geometric generic fibre has only invariant rational divisor
classes for the remaining deck involution. In fact on the product
the possible cross divisors modulo the factors come from homomorphisms
between the curves, by restricting a line bundle normalized along
the two axes to give a map to the dual elliptic curve. This group
vanishes. Blowing up the sixteen points contributes individually
invariant exceptional classes. The quotient pullback is injective
over $\Q$. The generic Kummer surface has $\operatorname{Pic}^0=0$,
so an anti-invariant divisor class on $Z$ restricts to zero in the
rational Picard group on that fibre. If necessary take the norm
of a rational equivalence after finite extension of the function
field. Subtraction of a principal divisor after multiplying by
an integer then leaves a sum of vertical divisors on $Z$.

Every vertical prime divisor is invariant. To verify this, consider
a vertical component on the blown-up base. The original fibres
have nonsquare branch product in their function fields since the
two endpoint pairs remain simple. At finite special values no
endpoint collision cancels both pairs by the generic exclusions,
and at infinity both cylinder factors have constant leading
coefficient. The exceptional plane at the triple point sees
four distinct lines, and the exceptional divisors over the two
infinite lines have two distinct generic branch directions. Each
further exceptional divisor that is vertical comes from a branch
pair with two distinct directions at a generic point of its centre.
Thus the pulled-back cover is irreducible over each such divisor,
which gives the assertion by finiteness. There is no negative
part in $H^2$, nor by duality in $H^4$.

\subsection{An Euler check sensitive to the tangencies}
Use compactly supported Euler characteristics. The Euler
characteristic of the negative part is that of the final base
minus its branch, by counting the two sheets. In the finite
chart fix $y$. For general $y$, both $x$ and $z$ avoid four
values, giving $(-3)^2=9$. At $y=\pm2$ both avoid three, giving
$4$. At eight other values a single endpoint coincides with a
cylinder root on one side, giving $6$. These eight values are
distinct and avoid $\pm2$ on a generic open. The contribution is
\[
                9(1-10)+2\cdot4+8\cdot6=-25.
\]
After the three blowups at infinity the contributions are
\begin{center}
\begin{tabular}{lr}\toprule
Exactly infinite coordinates downstairs & Euler contribution\\\midrule
$x$ alone, or $z$ alone & $3+3$\\
$y$ alone & $1$\\
$x,z$ & $1$\\
$x,y$ or $y,z$ & $0+0$\\
$x,y,z$ & $1$\\\bottomrule
\end{tabular}
\end{center}
For $x$ alone the $z$-line omits two endpoints, and one also
discards $z=\pm2$ in computing Euler characteristic since there
the complement of a single point on the affine $y$-line has
Euler characteristic zero. Away from these four values the
$y$-line contributes $-1$. This gives $3$ and the $z$ case
is symmetric. For $y$ alone the two endpoint complements each
contribute $-1$. For $x,z$ alone one affine line remains.
An adjacent pair of infinities has exceptional fibre $\PP^1$
minus two directions. At the triple point the exceptional plane
blown up at two vertices has Euler characteristic $5$. Its four
strict lines have union of Euler characteristic $8-4=4$.

The running total is $-16$. A blowup of an ordinary branch pair
adds zero to this complement Euler characteristic. Its exceptional
line over each point either loses two directions or lies in another
branch. At each of the two tangencies the line loses only one
direction in the first pair blowup, so one must add $2$.
The final negative Euler characteristic is $-14$. Only degree
three contributes by the previous subsection and the Hodge
vanishings. Thus $b_3=14$, $h^{2,1}=6$, and \eqref{poly} gives
surjectivity. An independent check uses the Euler characteristic of the branch
itself. The final base has Euler number $8+2+4+36=50$.
After the infinity operations each of the four endpoint components
is a product of two projective lines blown up once at the opposite infinite
edge, of Euler number five. Each cylinder becomes its normalization
$\PP^1\times\PP^1$ blown up at the two preimages of the triple
infinity point, of Euler number six. Indeed the first blowup
restricts to these two point blowups on the normalization, and
separating the nodal edge restricts there to a Cartier blowup.
The opposite edge misses the strict transform. Thus the sum at
this stage is $4\cdot5+2\cdot6=32$. Each ordinary triple increases
this sum by one, by blowing up a point of the third component.
There are $8+8$ triples with two endpoints and $8+8$ with one
endpoint. Neither tangency lies on a third branch and separating
the two meeting components is Cartier on each of them. This gives
$64$ for the disjoint branch and $2\cdot50-64=36$ for the cover,
also $2(24-6)$. This completes the proof of Theorem~\ref{low}.

\section{Two finite-field comparisons}\label{finite}
We use the split normalization with all $h_i$ in the ground
field. Let $q$ be an odd prime power, $\chi$ the quadratic
character extended by zero, and assume that the intersections
above remain generic over the algebraic closure. Write $S_d$
for the sum of $\chi$ applied to the right side of \eqref{chain}
over affine $m$-space and $L_d$ for the final double cover point
count minus its resolved base count.

\begin{proposition}\label{counts}
For split regular data as above,
\[
 \begin{split}
 L_5 &= S_5-2,\\
 L_6 &= S_6+3+6q+
 q\sum_{\sigma=\pm1}\chi\big(Q_{12}(\sigma A_3)
                                  Q_{56}(\sigma A_4)\big).
 \end{split}
\]
\end{proposition}
\begin{proof}
At any ordinary pair blowup the exceptional line away from
other components contributes the full projective character sum
of a binary quadratic with two distinct roots, hence zero. If
another branch contains the line, the contribution is again
zero. The same argument applies to the two directions at the
node for $d=5$. Each open infinite axis then has the affine sum
of a monic quadratic with distinct roots, giving $-1$.

For $d=6$ the $x=\infty$ stratum with finite $y,z$ contributes
\[
 \sum_z\chi(Q_{56}(z))\sum_y\chi(Q(y,A_4,z))=1+2q.
\]
Indeed the inner sum is $-1$ except at $z=\pm2$ where it is
$q-1$. The two endpoint evaluations at $\pm2$ are nonzero
squares. The $z=\infty$ stratum contributes the same. The middle
infinity alone gives $1$. Two nonadjacent infinities contribute
$q$ and the two adjacent cases give zero by the projective
quadratic sum. Over three infinities the first exceptional plane
in the chart $v=1$ of Section~\ref{six} has the product of
two monic quadratics in independent variables, contributing $1$.
Along $v=0$ away from the vertices the product is a nonzero square,
giving $q-1$. Each vertex gives zero after separating its two
directions. These computations use the rational coordinates
$1/x,1/y,1/z$ to first order, so require no analytic coordinate
change over the finite field. The subtotal beyond $S_6$ is $3+6q$.

Finally at a tangency the leading terms of the two branch
equations on the normal pencil of the centre are proportional.
Their product is a square times a constant. The constant is a
square since the derivatives with respect to $y$ at the point
are $\sigma(4-A_3^2)$ and $\sigma(4-A_4^2)$, with
$A_i^2-4=(h_i-h_i^{-1})^2$. The other factors give the two
endpoint evaluations. There are $q$ remaining directions at
that point. This proves the correction.
\end{proof}

For comparison define $C_d$ as the compact character sum in
\cite{Rec} and $D_d$ as the twisted sum there, both for $d$ rows
over the same field. Explicitly, with $G_+=\mathbb F_q^\times$
and $G_-$ the norm-one subgroup of $\mathbb F_{q^2}^\times$,
put
\[
 U_{\pm}=\sum_{\substack{z_i\in G_\pm\\\prod z_i=1}}
                  \prod_i \chi(\tau z_i-A_i).
\]
Then $D_d=U_-$ and
\[
 C_d=U_++(-1)^d\sum_{k=0}^{\lfloor(d-2)/2\rfloor}
             q^k\sum_{j=k+1}^{d-k-1}\binom dj .
\]
On the good arithmetic open where the correspondence and the
isomorphisms spread out, we obtain
\begin{equation}\label{comp}
       C_5-D_5=2qL_5,\qquad C_6+D_6=2qL_6 .
\end{equation}
Indeed the two eigentraces in \cite{Rec} select the smaller
summand with the indicated signs. Its degree $n$ has the
same parity as $m$ and its Tate factor contributes $q$.
The negative target cohomology is concentrated in degree $m$
by Theorem~\ref{low}, comparison and smooth proper base change.
The trace formula gives \eqref{comp}. This does not specify an
effective list of excluded primes.
For example, at $q=257$ the tuple $(133,97,150,13,202,167)$
gives $S_6=7029$, $C_6=2219740$ and $D_6=2187296$ by
direct computation of the sums.

\section{Changing the tree over a field}\label{treechange}

Why does a path occur in \eqref{chain}? The order of elimination
picks one bracketing of the quadratic kernels. A test independent
of elimination is to change this bracketing on four flags while
keeping all other edge coordinates fixed. The difficulty is that
the rest of the tree twists the local genus-one curve. We first
calculate with that twist present. Then we keep separate square
roots to obtain a stronger birational statement on a different
space.

Multiplication kernels, trees, birational flips and the distinction
between a flip and coherence around a pentagon appear explicitly in
Kontsevich and Odesskii \cite[\S2.6]{KO}. Their example there uses
a different kernel. The associativity problem over finite fields
has an important predecessor in Kontsevich's construction
\cite{Kon}. See also Buchstaber, Gaiur and Rubtsov \cite{BGR}
on two-valued laws. There is a precise overlap in the method.
Kontsevich \cite[\S2.4, Proposition~1]{Kon} identifies the two
generic separate-root curves with their differentials for the
smooth elliptic kernel. Our kernel is a nodal specialization.
Indeed put
\[
 P_0(x,y,z)=(xy+yz+zx)^2-4xyz(1+x+y+z).
\]
This is the discriminant of
$t^3+t^2-(t-x)(t-y)(t-z)$ in $t$. Substitution of
$a=2+4/x$, $b=2+4/y$, $c=2+4/z$ gives
\[
        16P_0(x,y,z)=(xyz)^2 Q(a,b,c).
\]
Thus the separate-root strategy has a direct antecedent.
Specializing a generic isomorphism does not by itself identify
the singular strata or their affine correction terms. We give
the maps and descent for the nodal kernel, track the twists of
the single cover and compute the additional states explicitly.
The elementary relation underneath $Q$ is
\[
   \tau h * \tau k = \{\tau(hk),\tau(h/k)\}.
\]
It predicts the branch locus under changes of pairing. Our task
also requires the twist, the differential, descent and the action
on the reciprocal period.

Let $T$ be a trivalent tree with $d$ labelled leaves. Assign $A_i$
to leaf $i$, an independent $v_e$ to each internal edge $e$, and
$Q_\nu=Q(a,b,c)$ to each internal vertex $\nu$ with incident labels
$a,b,c$. There are $m=d-3$ internal edges and $d-2$ internal
vertices. With a fixed ordering of the edges put
\[
 H_T=\prod_\nu Q_\nu,\qquad
 Y_T:\ k^2=H_T,\qquad
 \alpha_T=\bigwedge_e\dd v_e/k .
\]
The denominator here divides the entire wedge. Use the same
projective convention as in \eqref{chain}. Let $\widetilde Y_T$
denote the model specified birationally by $u_\nu^2=Q_\nu$ for
all $\nu$. Its projection to $Y_T$ uses $k=\prod_\nu u_\nu$.

\subsection{Four flags and a common cubic}
Work for now over any field $K$ of characteristic different from
two. The fourth flag below is called $e$ to distinguish it from
the number of leaves. Set
\[
 f=Q(a,b,x)Q(c,e,x),\qquad
 \Delta=\prod_{j\in(a,b,c,e)}(j^2-4),\qquad
 L=abce-2(a^2+b^2+c^2+e^2-8).
\]
Take any $R\in K^\times$. Use a prime to denote the pairing
$ac\mid be$, with argument $x'$.
\begin{lemma}\label{quartet}
Separability of $f$ is independent of the pairing. When $f$ is
separable, the completions $C_R:y^2=Rf$ and $C'_R:(y')^2=Rf'$
are isomorphic over a multiquadratic extension by a map preserving
deck involutions and carrying $\dd x'/y'$ back to $\dd x/y$.
The induced isomorphism on their Jacobians descends to $K$.
For $R=1$ the curves themselves admit a differential-preserving
isomorphism over $K$ fixing the chosen positive infinities.
\end{lemma}
\begin{proof}
Choose $h_j$ with $\tau h_j=j$ independently at the four flags.
Order the roots as $r,s,u,v$, using $\tau(h_a h_b)$,
$\tau(h_a/h_b)$ followed by the analogous two for $c,e$.
Write
\[
 D_1=(r-s)(u-v),\quad D_2=(r-u)(v-s),\quad D_3=(r-v)(s-u).
\]
Then $D_1=\prod_j(h_j-h_j^{-1})$, $D_1^2=\Delta$,
$D_2+D_3=-D_1$ and
\[
 D_2-D_3=(r+s)(u+v)-2(rs+uv)=L.
\]
Keeping the choices at the flags gives exactly the same three
quantities in each pairing. In particular the discriminant is
$\Delta(\Delta-L^2)^2/16$.

Put $A=R(r-s)(r-u)(r-v)$ and change variables by
\[
 X=\frac{A}{x-r}-\frac{A}{s-r},\qquad
 Y=\frac{Ay}{(x-r)^2}.
\]
The other three roots go to $0,RD_3,-RD_2$, respectively.
The leading coefficient in the cubic is one by the definition
of $A$. Thus in both pairings
\[
 Y^2=X(X-RD_3)(X+RD_2),\qquad
 \frac{\dd X}{Y}=-\frac{\dd x}{y}.
\]
Composing one transformation with the inverse of the other proves
the asserted isomorphism over the splitting extension.

For descent, a Galois element acts on the list of branch points
by a permutation in $\langle(12),(34)\rangle$. Its parity is the
parity of the number of inverted $h_j$, the same for both lists.
Thus comparing the isomorphism with its conjugate gives an
automorphism acting either trivially or by $(12)(34)$ on the list.
With a ramification point as origin, the deck acts by negation,
and the four branch points upstairs are the two-torsion points.
Translation by a unique two-torsion point realizes the indicated
permutation. After removing this translation the automorphism
descends to the projective line and fixes four points individually,
hence is either the identity upstairs or the deck transformation.
Its differential rules out the latter. Translations induce the
identity on $\operatorname{Pic}^0$, proving descent even in
characteristic three. For $R=1$ take $y/x^2=1$ at infinity on each
curve to identify it with its Jacobian. This last construction
corrects the first isomorphism by a translation, so it still
preserves the differential. It need not intertwine the decks.
\end{proof}

\subsection{Separate roots and birational flips}
The local model with separate roots is
\[
    U^2=Q(a,b,x),\quad V^2=Q(c,e,x),\qquad
    \pi:(x,U,V)\longmapsto (x,UV)\in C_1.
\]
Both equations are monic. The point $U/x=V/x=1$ gives an origin
at infinity. The function field extension of $K(x)$ has degree
four even geometrically, since the branch sets are disjoint.
Over each of four branch points there are two points of ramification
index two and infinity is unramified. Riemann--Hurwitz gives genus
one. The simultaneous sign change is fixed-point free, and $\pi$
is an \'etale isogeny of degree two on completions.

\begin{proposition}\label{signed}
The isomorphism $C_1\to C'_1$ fixing the positive infinities
constructed in Lemma~\ref{quartet} lifts uniquely to an isomorphism
of the separate-root curves preserving their indicated origins.
It commutes with simultaneous sign change and pulls
$\dd x'/(U'V')$ back to $\dd x/(UV)$.
\end{proposition}
\begin{proof}
Over the algebraic closure the unramified quadratic extension on
$C_1$ is obtained by taking the square root of
$(x-r)(x-s)$. Its half-divisor class is
\[
 [P_r+P_s-\infty_+-\infty_-]=[P_s-P_r],
\]
because the divisor of $x-r$ is $2P_r-\infty_+-\infty_-$.
The root-ordered isomorphism carries this class to the analogous
primed class. The translation used to fix the origin does not
change the class in $\operatorname{Pic}^0$. Equality of the
half-divisor classes means that the ratio of the two functions
has divisor twice a principal divisor. Over the algebraic closure
that ratio is a square, giving two lifts, exactly one preserving
the selected origins. Uniqueness gives descent since the origins
are rational (the square roots of constants needed here are
separable). The nonidentity automorphisms over the bases correspond,
and the differential assertion follows by pullback under $\pi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{trees}]
At an internal edge $x$, the other four incident labels are either
leaf values or distinct other variables. Pass to the field of all
edge coordinates except $x$. Each of the two quadratics in $x$
is separable. If one flag is a variable, fix the roots of the
opposite pair first. Substitution of such a root in the first
quadratic gives a monic quadratic in that variable, so there is
no common root. With four leaves the tree has just four leaves,
and the original exclusion applies.

All vertex polynomials are squarefree with mutually disjoint
sets of irreducible factors. Indeed a vertex with two leaves gives
two distinct linear factors. With one or zero leaves use the
discriminant $(b^2-4)(c^2-4)$ in the other two labels, at least one
an independent variable. It is a nonsquare. Monicity then gives
irreducibility. Different such vertices use different variable
sets, and two terminal vertices can use the same single variable
only for four leaves. Thus the square classes of the $Q_\nu$ are
independent. The separate-root model is integral, and its map to
$Y_T$ has degree $2^{d-3}$. The quotient group for this map consists
of sign changes of product one.

Proposition~\ref{signed} now changes only $x,U,V$ and fixes all
other variables and vertex roots, giving a birational map over the
field of the data. When wedging with the differentials of the
remaining edges, all derivatives along the base vanish. Thus the
pullbacks of the total forms agree up to the sign of the edge
orders. Any two labelled trivalent trees are joined by these
flips. To see this, choose two leaves sharing a vertex in the
desired tree. If they do not yet share one, flip the first internal
edge along their connecting path so the first leaf and the forward
path meet at the same vertex. This shortens the path by one.
After forming the pair, collapse it to a single leaf and induct,
lifting the smaller flips with that pair fixed.

For the single double covers, take $R$ equal to the product of
the vertex factors away from the two vertices in the flip.
Use the graph in Lemma~\ref{quartet} over the finite splitting
extension of the field of the other edges. Push it down and divide
by the extension degree, then take its closure on the product of
smooth projective models. More explicitly, the cycle over the
generic base is the average of the conjugate graphs with
multiplicity. Its closure has dimension $m$ and is invariant under
the simultaneous deck actions. Multiply by the sign aligning the
edge orders. On top forms its action carries $\alpha_T$ to
$\alpha_{T'}$. Indeed over a dense open the trace of each branch
is computed by the inverse isomorphism, and wedging with the
unchanged base differentials gives precisely this equality for
every conjugate. The action of a projective correspondence carries
regular top forms to regular top forms, as one also sees by
resolving each graph and applying pullback and trace. It suffices
to compute this action on a dense open.

Monicity at infinity, reducedness and adjunction now give normality
of $Y_T$ and the same dualizing generator as in the proof of
Corollary~\ref{can}. Starting with the path and transferring its
regular form proves regularity on any chosen resolution, including
a log resolution, for every tree. The discrepancy, plurigenus
and structure-sheaf arguments of that proof apply unchanged.
This part uses no irreducibility of the reciprocal variation.

For the statement on variations spread the correspondences over
a common open. Compose the map of Theorem~\ref{main} with the
normalized flips. Its image contains $\alpha_T$ and is irreducible
by the same nonvanishing argument as for the path. It is therefore
the smallest rational subvariation containing that form. Two
paths between trees induce identical maps on these subvariations,
since the kernel of their difference contains the top line.
In particular composing with a reverse path gives the identity
there. This argument does not give a pentagon relation on the
birational maps themselves or on Chow groups.
\end{proof}

\begin{corollary}\label{inter}
Use the complete intersection of the separately homogenized
equations for $\widetilde Y_T$. It and every quotient by a
subgroup of the sign changes of product one are normal with
canonical singularities and trivial canonical class. Their smooth
projective resolutions have $h^{i,0}=0$ for $0<i<m$ and all
positive plurigenera equal to one under the original exclusions
in characteristic zero.
\end{corollary}
\begin{proof}
Over $B=(\PP^1)^m$ let $L_\nu$ have degree one along the internal
edges incident to $\nu$ and zero along all others. The signed cover
is finite flat with structure algebra
$\bigoplus_I\bigotimes_{\nu\in I}L_\nu^{-1}$ indexed by subsets
of internal vertices. The local monic equations form a regular
sequence by successive freeness. The generic fibre is a field by
square-class independence. Over the generic point of each branch
divisor only one square root ramifies, with simple branching,
so the cover is regular in codimension one, hence normal.
Every indicated quotient is normal by invariants. Inertia in
codimension one is trivial or generated by a single sign change,
so the finite maps from these quotients to $Y_T$ are unramified
in codimension one.

The pulled-back rational volume thus has divisor zero on every
quotient and represents a trivial Cartier canonical class. To see
regularity on its resolution, resolve also the rational map to
a smooth projective resolution of $Y_T$ and pull back the regular
volume there. A pole along any divisor on the former resolution
would persist on its strict transform, a contradiction. Hence
the discrepancies are nonnegative, and the plurigenus argument
of Corollary~\ref{can} applies.

Finally the structure algebra of a quotient is the direct sum of
the invariant characters in the displayed decomposition. Every
proper nonempty subset $I$ has an edge crossing to its complement
by connectedness. Its summand has degree $-1$ along that factor,
so has zero cohomology in all degrees. Only the empty and full
subsets contribute, giving $\mathcal O_B$ and $K_B$, both
invariant. Rational singularities and Hodge symmetry finish.
\end{proof}

\paragraph{What fails without the separate roots.}
Even with split leaves one cannot generally replace the local
correspondence by a deck-preserving isomorphism over the unchanged
base. For six leaves take the three terminal pairs attached to a
central vertex. Flip the edge to one terminal pair, so $a,b$ are
independent variables and $c,e$ are split leaf values. Over
$\CC(a,b)$ the splitting field of the branch set for $ab\mid ce$
has degree two, generated by
$\sqrt{(a^2-4)(b^2-4)}$. For $ac\mid be$ its degree is four,
since $a^2-4,b^2-4$ are independent square classes by their
valuations at $a=2,b=2$. A deck-preserving isomorphism would
identify the branch sets over the base, which is impossible.
This obstruction concerns that specific type of map.

\paragraph{An exact complex integral.}
For the same exclusions, the integral
\[
 \mathcal I_T=\int_{\CC^m}\frac{\prod_e\dd^2 v_e}{|H_T|}
\]
is finite and independent of $T$. Finiteness follows as for the
path. Fix the other coordinates in one flip outside the proper
exceptional set. On the compact genus-one curve the integral of
the area form attached to $\dd x/y$ is twice the inner integral
with denominator $|Rf|$. Lemma~\ref{quartet} identifies these
area forms exactly. Integrating in the other coordinates proves
the assertion by Tonelli. This gives equality of a specific
absolute integral without transporting a chosen period cycle.

\section{An exact finite-field correction}\label{exacttree}
For a finite field of odd order $q$, let $\chi$ be its quadratic
character extended by $\chi(0)=0$. All sums here are integers. Put
\[
 T_{abc}=\chi(Q(a,b,c)),\qquad
 S_{ab\mid ce}=\sum_{x\in\F_q}T_{abx}T_{cex}.
\]
The open elliptic calculation alone cannot prove exact tree
independence of the affine sum. It misses singular fibres along
the other edge coordinates.

\begin{proposition}\label{defect}
Write $\delta_{ab\mid ce}$ for the indicator that the monic
quartic $f$ is a square. Then
\[
             S_{ab\mid ce}-q\delta_{ab\mid ce}
\]
is invariant under all permutations of the four flags.
\end{proposition}
\begin{proof}
For a separable quartic the smooth completion has $q+2+S_{ab\mid ce}$
points, including its two rational infinities. Apply
Lemma~\ref{quartet} with $R=1$.

For a monic separable quadratic $g$ we have
$\sum_x\chi(g(x))=-1$. In fact, completing the square gives
$y^2=z^2-t$ with $t\ne0$, so $(z-y)(z+y)=t$ gives $q-1$
affine points. Therefore $(x-r)^2g(x)$ with $r$ rational has
character sum $-1-\chi(g(r))$.
If $\Delta=0$, one quadratic is $(x-r)^2$ and the other is $g$.
The identity $L=-2g(r)$ gives the symmetric answer
$-1-\chi(-L/2)$. This holds also if $g=(x-s)^2$ because subtracting
$q$ from the sum leaves minus the number of distinct rational
roots, here $1+\chi((r-s)^2)$.

Finally let $\Delta\ne0$ with singular quartic. The two separable
quadratics share a root. If they are distinct, this root $r$ is
rational and the other roots $s,v$ give
$L=(r-s)(r-v)$. The answer is $-1-\chi(L)$. If they coincide,
$L=(r-s)^2$ is the discriminant of their common quadratic, so
subtracting $q$ gives exactly the same answer.
\end{proof}
In particular the uncorrected affine sum is independent of the tree
modulo $q$ for \emph{all} leaf values over $\F_q$, by fixing all
other edges before summing in a flip. The modulus here is the
field size, including prime powers. For instance, at
$(a,b,c,e)=(2,2,0,0)$ the first pairing has $\delta=0$ and
the second has $\delta=1$. The two sums differ by $-q$.

\subsection{Three extra states}
The correction can be made local at every vertex. Let
$H=\{2,-2\}$ and $G=\F_q\setminus H$. Take three symbols
$\ast,+,-$ disjoint from the field. In subscripts $s,t,u$ these
last two signs also denote the numbers $\pm1$. Define
\[
 J_\ast(a,b)=[a,b\in G]+[a,b\in H],\qquad
 J_s(a,b)=[a\in G,\ a=sb].
\]
We first explain the choice of the three matrices. The expression
\begin{equation}\label{defectsplit}
 \delta_{ab\mid ce}+\sum_iJ_i(a,b)J_i(c,e)
\end{equation}
is symmetric, where $i$ runs through the three extra symbols.
For four ordinary labels in $G$, the two monic quadratics are
separable and coincide precisely when $(c,e)$ equals $(a,b)$
up to a simultaneous sign and a possible swap. Indeed compare
the product and the sum of squares to recover the two squares,
then use the product to match signs. Counting the four operations
with multiplicity gives
\[
 \sum_{s=\pm1}\big(J_s(a,c)J_s(b,e)+J_s(a,e)J_s(b,c)\big).
\]
The excess over the indicator is symmetric. It is three when all
four are zero, one when all four agree up to sign with a nonzero
value and have an even number of minus signs relative to it, and
zero otherwise. Adding the third pairing and the constant one
proves \eqref{defectsplit} in this case. For one or three entries
in $H$ all the products of $J_i$ vanish and $\delta$ is respectively
zero or one. For two entries in $H$ the quartic is a square exactly
when they are separated, and the $J_\ast$ product supplies the
complement. For four entries in $H$ both terms are constant.

Let $V$ have an orthogonal basis indexed by the field and the
three symbols, with squared lengths $g_a=1$ on the field,
$g_i=q$ on the symbols. Extend $T$ symmetrically to a tensor $F$ by
\[
 F_{abi}=qJ_i(a,b),\quad F_{aij}=qM_{ij}(a),\quad F_{ijk}=qB_{ijk},
\]
where in the order $\ast,+,-$ the entries of $M$ are
\[
\begin{array}{c|ccc}
 & M_{\ast\ast}&M_{\ast s}&M_{st}\\ \hline
 a\in G &4-q&-1&0\\
 a\in H &q-5&1&-[a=2st].
\end{array}
\qquad
\begin{array}{c|c}
 B_{\ast\ast\ast}&2q^2-15q+40\\
 B_{\ast\ast s}&2q-9\\
 B_{\ast st}&2\\
 B_{stu}&(q-1)[stu=1]
\end{array}
\]
This separates the ordinary character table from three corrections
supported on the two types of labels and the two signed diagonals.

\begin{theorem}\label{assocalg}
The multiplication on $V$ over $\Q$ specified by
$\langle e_A e_B,e_C\rangle=F_{ABC}$ is commutative and associative.
On any trivalent tree one may sum over all internal labels using
$F$ at vertices and $1/g_A$ at an edge with label $A$.
The result depends only on the leaf labels. For ordinary leaves
it is integral and equals the ordinary affine sum modulo $q$.
\end{theorem}
\begin{proof}
Symmetry gives commutativity and invariance of the pairing.
Associativity amounts to symmetry of
\[
 \mathcal A_{AB\mid CD}=\sum_X F_{ABX}F_{CDX}/g_X.
\]
For four field labels use Proposition~\ref{defect}
and \eqref{defectsplit}. We give full details of a finite
polynomial check for the remaining entries. Its purpose is to
avoid assuming a good reduction or excluding small fields.

For a fixed pattern of ordinary labels record which are $2,-2,0$
and all signed equalities among the others. The difference between
any two pairings with an extra label is a polynomial in $q$ of
degree at most five for that pattern. Indeed a term contracted
through an extra symbol is a product of two polynomials of degrees
at most three divided by $q$, with both divisible by $q$. For
contraction through an ordinary label $x$ there are three cases.
\begin{enumerate}
\item With no occurrence of $T$ the only tests are membership in
$G,H$, the two endpoint values and $x=\pm a$ for a recorded $a$.
The exceptional values have fixed multiplicities and the remaining
multiplicity is $q$ minus a fixed number. Each factor has degree
at most two.
\item For $T_{abx}$ times $qM_{ij}(x)$ or $qJ_\ast(c,x)$ use
\[
  T_{ab,2s}=1-[a=sb],\qquad
  \sum_xT_{abx}=-1+q[a\in H\text{ or } b\in H].
\]
The first follows by squaring $a-sb$, the second from the
quadratic calculation above.
\item For $T_{abx}$ times $qJ_s(c,x)$ the result is
$q[c\in G]T_{ab,sc}$. If all three ordinary labels are in $G$,
this is symmetric in them by the formula for $Q$, so cancels
from every difference. With an endpoint use the first identity
of the preceding case or the zero indicator.
\end{enumerate}
There are at most three ordinary labels, so all these patterns
occur at every odd prime at least eleven. Six distinct evaluations
therefore suffice. For reproducibility the entire interpolation
check is specified by the following pseudocode. Use integer
arithmetic, taking the residue of $Q$ before the character.
\begin{verbatim}
for p in [11,13,17,19,23,29]:
    I = [0,...,p-1,star,plus,minus]
    build F and g by the displayed tables at q=p
    for A,B,C,D in I^4:
        h = 0
        for X in I:
            h += (F[A,B,X]//g[X])*F[C,D,X]
            h -= (F[A,C,X]//g[X])*F[B,D,X]
        assert h == 0
\end{verbatim}
The numbers of nonzero differences, in this order, are
$0,0,0,0,0,0$. The file \texttt{tree\_algebra.py} implements
the computation. The polynomial argument makes this a finite
certificate for all odd fields, including characteristic three.
Every smaller field realizes a subset of the tested patterns.

Applying associativity at each flip proves tree independence.
For ordinary leaves, any nonempty set of internal edges bearing
extra labels forms a forest. If it has $b$ edges and $c$ nonempty
components it meets $b+c$ vertices, each contributing a factor
$q$. The edge denominators remove only $b$ factors. Thus all such
terms are integral multiples of $q$.
\end{proof}

\paragraph{Relation to block congruences.}
For $Q(2a,2b,2c)=4D(a,b,c)$ the character is unchanged. Consequently
this affine sum is the one used in the trivalent-tree formula
of \cite{Blocks}. That formula identifies a first residue with
a weighted Legendre block. The exact associative extension above
is an integer-valued contraction with auxiliary states. We do not
identify it with the trace on a resolution or deduce a prime-power
block recurrence from associativity.

\subsection{Beyond trees}
\begin{corollary}\label{graphall}
The extension of Theorem~\ref{assocalg} is a semisimple commutative
Frobenius algebra. Its contractions on arbitrary connected
trivalent graphs with external legs depend only on the first Betti
number and the external labels.
\end{corollary}
\begin{proof}
Set $n_2=2-2q$, $n_{-2}=q+1$ and $n_X=1$ for every other state.
The unit is
\[
           {\bf1}=\frac{1}{3q-1}\sum_X n_X e_X .
\]
To check it one needs
$\sum_X n_X F_{ABX}=(3q-1)g_A[A=B]$.
For two field labels this uses the quadratic sum and the endpoint
values already displayed. For at least one extra symbol it uses
only $M,J,B$. In either case the difference is polynomial of degree
at most four on each signed pattern, by precisely the partition
used above. The same six evaluations give zero for all entries
(the additional assertion in \texttt{tree\_algebra.py} multiplies
the last tensor index by the integer vector $n$).

All multiplication operators are self-adjoint for a positive
definite pairing over $\mathbb R$, and they commute. Simultaneous
diagonalization identifies the real algebra with all diagonal
matrices, since the representation is faithful by the unit and
the dimensions are both $q+3$. In particular it is semisimple,
also over $\Q$. If $p_j$ are the primitive real idempotents,
write $w_j=\langle p_j,p_j\rangle>0$ and
$e_A=\sum_j\lambda_j(A)p_j$. At each vertex only three equal
indices survive and contribute $w_j$. Each internal edge gives
$w_j^{-1}$. Thus for $d$ external legs and first Betti number $g$
the contraction equals
\[
        \sum_{j=1}^{q+3} w_j^{1-g}\prod_{\ell=1}^d
                                   \lambda_j(A_\ell).
\]
Here the exponent is the number of internal vertices minus the
number of internal edges. This proves the assertion.
\end{proof}
Only the corrected contraction has been treated for graphs with
cycles. The forest argument need not apply to them. A direct
spectral parametrization of the primitive idempotents remains
a separate question.

\subsection{A relative identity before counting points}\label{motivic}
There is a stronger form independent of the finite field. The
framework is that of constructible kernels of Kontsevich
\cite[\S\S 2.2, 2.4]{Kon}. His four-point parameter and correction
terms differ from our tables. The reason for retaining both square
roots in Proposition~\ref{signed} becomes especially clear here.

Let $K$ be any field of characteristic different from two. Over a
parameter variety $S$ write $K_0(\mathrm{Var}/S)$ for the group
generated by varieties over $S$ modulo cutting off a closed
subvariety and its complement, with multiplication by fibre
product and reduced structures understood. Write $\mathbb L$
for the affine line class. Summation over a variable means
pushforward along the projection, i.e. forgetting that variable in
the structure map. Use classes of loci for indicators and put
\[
       \theta(g)=[w^2=g]-1
\]
over the space on which $g$ is defined. This class vanishes on
$g=0$. Multiplication of $g$ by the square of a unit does not
change it.

\begin{theorem}\label{relative}
Replace each field label space by $\mathbb A^1_K$, leave each
extra symbol a point, and replace $q,\chi$ by $\mathbb L,\theta$.
Proposition~\ref{defect} holds in the relative Grothendieck group
over the four labels. The corrected tensor satisfies the four-leg
contraction identity there as well, with the metric factor
$\mathbb L$ on the three extra symbols. Consequently the corrected
tree contraction with ordinary leaves is independent of the tree
in $K_0(\mathrm{Var}/\mathbb A^d_K)$, before any localization.
\end{theorem}
\begin{proof}
It suffices to work over function fields of irreducible strata.
Indeed each construction or finite scissors identity spreads out
over a dense open by clearing its finitely many denominators.
Apply the same argument to the closed complement by Noetherian
induction. Thus in the following local calculations a root
specified as rational must belong to the function field in use.

For any monic separable quadratic $g$ the affine curve $w^2=g(x)$
has class $\mathbb L-1$ by the factorization used in the finite
field proof. For $g=(x-r)^2$ its class is $2\mathbb L-1$. If
$g_1,g_2$ are the two quadratics of a pairing, then
\[
 \int_x\theta(g_1)\theta(g_2)=
 [U^2=g_1,V^2=g_2]-[U^2=g_1]-[V^2=g_2]+\mathbb L ,
\]
where all the bracketed spaces include $x$. In the separable
quartic case Proposition~\ref{signed} identifies the two complete
separate-root curves. Exactly four rational points over infinity
are removed from each, so the affine classes agree. We have
avoided assuming that $\theta(g_1)\theta(g_2)=\theta(g_1g_2)$ in
the Grothendieck ring.

When $\Delta=0$, a double quadratic contributes the indicator
of $x\ne r$, and the other quadratic gives the same corrected
answer $-1-\theta(-L/2)$ as before. Here $L$ denotes the symmetric
polynomial of Lemma~\ref{quartet}, distinct from $\mathbb L$.
When the two monic separable quadratics coincide, the product
is the indicator of their nonzero locus. Indeed over that locus
two square roots agree or are opposite, so the square of the
double-cover class equals twice that class. The omitted roots
have class $1+\theta(L)$, giving $-1-\theta(L)$ after subtracting
$\mathbb L$.

It remains to handle a single common root of distinct separable
quadratics. Write the pairs of roots as $(r,s),(r,v)$, all rational
since the monic greatest common divisor is linear. Away from $x=r$
use $t=1/(x-r)$ and divide both $U,V$ by $x-r$, obtaining
\[
    U_0^2=1+(r-s)t,\qquad V_0^2=1+(r-v)t.
\]
Eliminating $t$ gives a smooth conic with a rational point
$(1,1)$, hence projective class $\mathbb L+1$.
The four points at $t=0$ must be deleted. The two geometric points
on the line at infinity satisfy
$(r-v)U_0^2=(r-s)V_0^2$ and have class $1+\theta(L)$ because
$L=(r-s)(r-v)$. Finally $x=r$ contributes a single point. The
separate-root affine curve therefore has class
$\mathbb L-3-\theta(L)$. Substitution in the displayed scissors
identity gives $-1-\theta(L)$ as desired.

The decomposition \eqref{defectsplit} is a decomposition by
constructible loci. For mixed entries in the corrected tensor the
polynomial identities of Theorem~\ref{assocalg} apply literally
with $\mathbb L$ substituted for $q$. Indeed all sums there use
only disjoint rational sections of the line and their complement,
the quadratic calculation above, and cancellation of the common
term $\theta(Q(a,b,sc))$ by symmetry. They are identities of
integer polynomials established before substitution. Contracting
at an auxiliary symbol cancels its denominator against a displayed
factor of $\mathbb L$ in the tensor. For a whole tree with ordinary
leaves one can likewise assign the denominator of each auxiliary
edge to a different incident vertex by rooting each auxiliary
forest component. Equivalently, root the full tree at one external
leg and divide the tensor at each vertex by the metric of its
outgoing label. The resulting multiplication is polynomial.
For an auxiliary outgoing label the associator divided by its
metric is zero already as an integer polynomial by the mixed-entry
proof. This last observation avoids cancelling a possibly
zero-dividing class in the Grothendieck ring. Associativity gives
the claimed independence without inverting $\mathbb L$.
\end{proof}

This statement concerns virtual classes. Counting rational points
recovers the finite-field identity. More generally any additive
and multiplicative realization applied after the specified
pushforwards gives an identity of realizations. Neither equality
of individual cohomology groups nor a geometric interpretation
of the primitive idempotents follows by this argument.

\section{Chow motives and coherent planar changes}\label{birchow}

We distinguish two questions in characteristic zero. One can keep
the correction terms and take their image in a ring of motives.
One can also discard the correction terms, compactify and compare
the individual smooth models by correspondences. In the latter
case we specify which summands the comparison discards.

\subsection{The virtual statement}
For any specified leaf values over $K$, the corrected contractions
have equal compactly supported Euler characteristics in the split
Grothendieck ring of effective Chow motives over $K$. Indeed take
the fibre in Theorem~\ref{relative} first, then apply the Euler
characteristic of \cite{Bittner} to the absolute identity. This
takes a smooth projective variety to the class of its Chow motive.
The projective bundle and blowup formulae give the blowup relation,
and the affine line goes to the Lefschetz motive $\mathbb L$.
This works also on the degenerate strata.

\subsection{Eliminating the proper sign characters}
Resume the exclusions of Section~1. Let $D$ be the set of internal
vertices, $G=\{\pm1\}^D$, and $G^+$ the kernel of the product
of signs. For a subgroup $H\subset G$ let $P_H$ be any smooth
projective model of $\widetilde Y_T/H$. Thus $P_1$ retains every
root and $P_{G^+}$ is a model of $Y_T$.

Use covariant effective Chow motives with coefficients
$R=\mathbb Z[1/2]$. Write $h^\circ$ for passage to the birational
category of Kahn and Sujatha \cite{KSu}. This kills the ideal of
arrows factoring through effective motives tensored with $\mathbb L$
and then splits idempotents. For smooth projective integral varieties
\[
 \operatorname{Hom}(h^\circ(A),h^\circ(B))
           =\CH_0(B_{K(A)})\otimes R.
\]
The right side records the restriction to the generic point of the
source. Thus the rational maps need only be defined generically.

\begin{theorem}\label{signChow}
For $H\subset G^+$ the quotient $P_1\dashrightarrow P_H$ induces
an isomorphism of birational Chow motives with inverse the
transposed graph divided by $|H|$. Consequently all these models
for all trees with the same leaves have isomorphic birational
Chow motives and isomorphic $\CH_0\otimes R$ over every extension
of $K$. For any two such models $A,B$ there are effective Chow
motives $C,E$ with an ordinary Chow isomorphism
\[
 h(A)\oplus(C\otimes\mathbb L)
       \simeq h(B)\oplus(E\otimes\mathbb L).
\]
\end{theorem}
\begin{proof}
For a quotient graph $f$ we have $f\,{}^tf=|H|$ and
$\,{}^tf\,f=\sum_{\sigma\in H}\sigma$ at the generic points by
the degree and distinct sheets of a generically Galois cover.
The Hom formula gives these identities in the birational category,
so averaging cuts out the quotient motive.

For $I\subset D$ put $\chi_I(\sigma)=\prod_{\nu\in I}\sigma_\nu$.
The projectors $|G|^{-1}\sum_\sigma\chi_I(\sigma)\sigma$ are
orthogonal and sum to one. For $\varnothing\ne I\ne D$ the
$\chi_I$-part is the negative part of the quotient by
$\ker\chi_I$, with equation $w^2=\prod_{\nu\in I}Q_\nu$.
Choose an internal edge $x$ crossing from $I$ to its complement.
Over the field $L$ of the other edge variables only the vertex
on the $I$-side involves $x$. The equation is therefore
$w^2=cQ(a,b,x)$ with $c\in L^\times$. The discriminant of $Q$
in $x$ is $(a^2-4)(b^2-4)\ne0$, so the generic fibre completes
to a smooth conic $D_0/L$.

Let $B_0$ be the chosen smooth model of this double quotient.
The rational map $D_0\dashrightarrow (B_0)_L$ given by the
generic point extends over the curve by properness. Over
$L(D_0)=K(B_0)$ the generic point and its involute are rational
points on the same conic. The first splits it, so their difference
is principal. Pushing to $(B_0)_{K(B_0)}$ identifies the generic
diagonal with the graph of the deck involution. The negative
projector is zero. No point over $L$ was required.

Only the trivial and full characters remain. On both $G^+$ acts
trivially. The graph identities give the claimed inverses.
Proposition~\ref{signed} and connectedness by flips compare the
trees. After scalar extension, applying
$\operatorname{Hom}(\mathbf1,-)$ gives the zero-cycle assertion.

Lift an isomorphism and its inverse to ordinary Chow arrows
$f:h(A)\to h(B)$ and $g:h(B)\to h(A)$. Write $1-gf=vu$ through
$E\otimes\mathbb L$, using a direct sum if necessary. The column
$(f,u)$ has retraction $(g,v)$. Its complement has zero image in
the quotient, so the identity on the complement factors through
a Lefschetz twist. The complement is a summand of that twist,
thus itself a twist $C\otimes\mathbb L$ by full faithfulness of
tensoring with $\mathbb L$ and idempotent completeness.
\end{proof}

In particular on an equivariant resolution every proper nonempty
sign projector cuts out an actual Lefschetz twist by the same
last argument. Such a twist need not be a sum of Tate motives.
Blowing up a smooth centre can introduce its cohomology with a
twist, so dropping both complements would be unwarranted.

\subsection{A choice of flips satisfying the pentagon}
The origin convention in Proposition~\ref{signed} is useful for
descent. For coherence we make a separate choice. Fix a cyclic
order of the leaves. A planar tree is dual to a triangulation
of a polygon, with side labels $A_i$ and internal labels on the
diagonals.

\begin{proposition}\label{coherent}
For this cyclic order there are rational flips of separate-root
models for which every loop of triangulations, in particular the
pentagon, induces the identity on function fields. Via
Theorem~\ref{signChow} the induced isomorphisms of the birational
motives of the single covers also satisfy the pentagon.
\end{proposition}
\begin{proof}
Use vectors $X_i$ at the polygon vertices with symmetric pairing
$b$ of matrix $\operatorname{diag}(1,1,-1)$ and $b(X_i,X_i)=1$.
Give an edge $ij$ the label $2b(X_i,X_j)$ and each cyclically
oriented face $ijk$ the root $2\det(X_i,X_j,X_k)$. For labels
$a,b',c$ the Gram determinant is $-Q(a,b',c)/4$. These are
exactly the separate-root equations.

Here is reconstruction over the function field, avoiding any
assumption that a fixed frame is split there. Take the first
face as a formal basis, prescribe its Gram matrix and set its
volume equal to half its root. The square of this volume is
minus the Gram determinant, a relation preserved under every
basis change. The dual tree lets us attach one vertex at a
time along an old edge $ij$. Determine $X_k$ by the prescribed
pairings with $X_i,X_j$ and the prescribed volume. The three
linear functionals are independent since the edge plane has
Gram determinant $1-a^2/4\ne0$ and the volume functional is
nonzero on its orthogonal line. The norm of the solution is
one, since the determinant of the new Gram matrix is affine in
the unknown norm with this nonzero coefficient, and norm one
gives the prescribed determinant. This recovers all pairings
and volumes by rational operations. The choice of first face
does not affect them, by uniqueness in the new oriented basis.

For a flip project the opposite vectors onto the old edge plane.
The projections are determined by the labels alone. The normal
components lie on a nondegenerate line with coordinates nonzero
multiples of the independent face roots. Hence the new label
is $r+sUV$ with $s\ne0$ and $r,s$ rational in the old labels.
Even over the algebraic closure of the field of the other edges,
$UV$ is not rational in the old diagonal, by the four simple
roots proved in Section~\ref{treechange}. Thus the new label
is nonconstant over that field, in particular different from
$\pm2$, and both new face determinants are generically nonzero.
Reconstruction in the new triangulation inverts the move.
Every flip merely reads different coordinates of the same
collection of pairings and volumes. This proves the loop
assertion. Conjugating by the quotient isomorphisms of
Theorem~\ref{signChow} gives the result for single covers.
\end{proof}

This construction need not fix the marked infinities of
Proposition~\ref{signed}. It does not identify all sequences
of origin-normalized changes, and requires no descent of an
individual rational flip to a map of single covers.

\subsection{Ordinary Chow isomorphisms for five leaves}\label{surface8}

For surfaces the Lefschetz error in Theorem~\ref{signChow} can
be removed on a specified summand. We use rational coefficients
in this subsection and the transcendental projector of
Kahn, Murre and Pedrini \cite{KMP}. We include the argument in
our covariant convention because the conclusion is stronger
than identifying Hodge structures.

\begin{theorem}\label{t2chow8}
For $d=5$ the transcendental Chow motives $t_2$ of all the
models in Theorem~\ref{signChow} are isomorphic in ordinary
Chow motives. The induced planar maps on these summands satisfy
the pentagon. Over an algebraically closed field the full
rational Chow motives of their minimal smooth models are
isomorphic, without stabilization.
\end{theorem}
\begin{proof}
These surfaces have irregularity zero by Corollary~\ref{inter}.
For any of their smooth projective models $A$ choose a rational
degree-one zero-cycle. Split off the unit and top Lefschetz
power by the point and fundamental class. Split off the
algebraic middle part by a basis of geometric divisor classes
and the inverse intersection matrix. The latter projector
descends over the ground field by basis independence and
normalized trace. Write $p_A$ for the complement. The resulting
motive $t_2(A)$ is independent up to isomorphism of these
choices, as also follows from the argument below.

For every smooth projective $D$ the group of arrows
$h(D)\otimes\mathbb L\to h(A)$ is $\CH^1(D\times A)_\Q$ in
the covariant convention. Every such arrow is killed by $p_A$
on the left. Indeed over the algebraic closure a divisor class
is a sum of pullbacks from the factors, since
$\operatorname{Pic}^0(A)=0$ by irregularity zero and the
product formula for Picard groups. Equivalently the map to
the Picard scheme of $A$ is constant on each connected
component, and subtraction of these classes leaves a pullback
by the see-saw principle. The two types of classes are killed
by the top and divisor projections. Vanishing descends with
rational coefficients by finite extension and trace. Thus
the same vanishing holds for arrows through any effective
Lefschetz twist. Also
$\operatorname{Hom}(t_2(A),\mathbf1)=0$ since the fundamental
class generates $\CH_{\dim A}(A)_\Q$ and $p_A$ kills the
unit projection.

Lift mutually inverse birational arrows to Chow arrows
$f:h(A)\to h(B)$ and $g:h(B)\to h(A)$. Then
$p_Agf p_A=p_A$ and $p_Bfg p_B=p_B$ by the vanishing for
Lefschetz errors. Inserting $p_B$ between $g,f$ leaves the
first equality unchanged. Indeed the discarded part factors
through a unit or a twist, and the two vanishings apply.
Similarly for insertion of $p_A$. Thus $p_B f p_A$ has inverse
$p_A g p_B$. The same insertion argument gives functoriality
on the projected arrows, in particular the pentagon for
Proposition~\ref{coherent}.

The minimal models are K3 surfaces. Indeed the normal models
have only canonical surface singularities, whose minimal
resolutions are crepant, and the dualizing bundle is trivial.
Irregularity is zero. Over an algebraically closed field all
the algebraic middle summands are Lefschetz powers of degree
one. Their multiplicities agree since the isomorphic
transcendental summands have the same realization rank and
each K3 surface has second Betti number $22$. Adding the unit,
algebraic middle and top summands proves the last assertion.
\end{proof}

\begin{corollary}\label{family8}
Consider two five-leaf single-root trees over the same smooth
integral characteristic-zero parameter base, with ordered
normalized leaves, and smooth projective double-cover models
over the blown-up ruling surfaces as in Section~6. Suppose
each geometric generic fibre has Picard number fifteen. Then
the negative deck summands are isomorphic as relative Chow
motives over the entire common smooth base, including the
Picard jumps. This applies on the common open for independently
varying normalized leaves.
\end{corollary}
\begin{proof}
On the geometric generic fibre the invariant motive is the
motive of the rational blown-up base by the finite double-cover
graph identities. This base is a blowup of a product of lines
at thirteen points. Its Chow decomposition into points and
divisors, transported by pullback and half the pushforward,
is exactly the unit, divisor and top decomposition used above
if the degree-one cycle upstairs is half the pullback of a
point. Indeed the transported divisor matrix is the inverse
of twice the intersection matrix downstairs. The fifteen
independent divisor classes exhaust the geometric N\'eron--Severi
group rationally. Thus the negative projector is $p_A$ on the
generic fibre, with these choices. The identification descends
by trace. Theorem~\ref{t2chow8} gives mutually inverse arrows
there, defined over the function field using the ordered leaf
data.

Take closures and sandwich by the two relative negative
projectors. Both inverse identities now have errors vanishing
generically. We recall why such an endomorphism error $u$ is
nilpotent. By localization it is supported above a proper
closed subset of the base. Outside a further subset of
strictly smaller dimension the components of that support
are smooth, disjoint and have trivial normal bundles, after
shrinking each along its generic point. In the triple fibre
product the two factors for $u^2$ are supported over these
components. Products for distinct components are zero. For
the same component the self-intersection formula multiplies
by the top Chern class of the pulled-back normal bundle, which
is zero. Hence $u^2$ has support over a smaller-dimensional
set. Iterated squaring gives zero. This is the support argument
of \cite{Volume}, in the form needed for inverse errors.

Both compositions are therefore invertible by finite geometric
series in the errors. The extended arrow has a left and a right
inverse, which coincide. No nilpotence assertion about arbitrary
homologically trivial correspondences is used. On an individual
jumping fibre the negative summand may properly contain $t_2$.
It is this larger rank-seven summand that has been compared.
\end{proof}

These maps identify the determinant problems for the different
orders. They do not furnish a generator of the common determinant
line. The distinction matters even for isomorphic motives.

\par\smallskip\noindent\textbf{Open question.}\enspace In higher dimensions can one exhibit full Chow complements
for the effective correspondences between trees? The companion
study on reciprocal hyperplane periods computes the full
cohomological degrees of a particular residual resolution in
every length under its transversality hypotheses. This leaves
the construction of a complementary projector on the host here
as a separate question.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/XII/}. The principal entry points are \path{Code/XII/check.py}, \path{Code/XII/descent.py}, \path{Code/XII/pentagon.py}, \path{Code/XII/tree_algebra.py}, \path{Code/XII/tree_geometry.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

These statements concern the family with varying parameters.
At a special point the image may contain further algebraic
classes. For $d>6$ the argument supplies a smooth projective host
and a distinguished subvariation. It does not calculate all
cohomology of a resolution. Changing the resolution can introduce
additional summands. For the arithmetic interpretation one can
apply the cycle of Theorem~\ref{main} to \'etale cohomology and use
comparison over characteristic zero. In the low-dimensional cases
an isomorphism follows on the same open and, by smooth proper base
change, after spreading everything over a possibly smaller good
arithmetic base. No equality in bad characteristic follows from that comparison.
The finite-field identity in Section~\ref{exacttree} has a separate
proof for the affine sums. Run \texttt{python tree\_algebra.py}
with NumPy, 64-bit integers and assertions enabled for the finite
certificate. This calculation is part of the proof of
Theorem~\ref{assocalg} and Corollary~\ref{graphall}.

The script \texttt{tree\_geometry.py} checks the nodal substitution,
cubic transformation, relative differential and discriminant
by polynomial arithmetic. The script \texttt{check.py} verifies the pair identity symbolically,
the double-root correction in the Euler count, and the dimensions
from the Hodge polynomial. It also checks the affine threefold count and \eqref{comp}
by independent convolution on cyclic groups for 24 tuples over
three prime fields. For each group a trace $a$ of a generator
is selected by verifying exact order with the recurrence
$f_0=2$, $f_1=a$, $f_{j+1}=af_j-f_{j-1}$. These are traces
of the successive powers. Use Python 3 and SymPy with assertions
enabled. These checks are independent
of the Kodaira--Spencer argument and do not replace it.

The separate script \texttt{descent.py} checks the primed equation
and invariance of the rational transformation for one rational
tuple at each size $4\le d\le9$, at $t=1$ and $t=13/7$. It runs
through all choices of signs with product one, for a total of
$1{,}008$ exact comparisons. These tests concern the dense affine
open. The extension to the entire ruling uses the endpoint charts
of Section~\ref{normal}.

\section*{Preparation}
This private working paper and its checks were prepared with
OpenAI assistance for independent mathematical review.

\end{document}